\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[scaled=0.93]{helvet}
\usepackage{amsmath,amssymb,booktabs,microtype}
\usepackage[letterpaper,hmargin=1in,top=0.94in,bottom=0.94in,headheight=14pt,headsep=16pt,footskip=26pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{15515A}
\definecolor{muted}{HTML}{42545D}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdfauthor={Joshua Wicoff},pdfsubject={Open Inquiry, preprint v1.0, 26 December 2026},
pdftitle={Side counts for simple Venn diagrams of convex polygons}]{hyperref}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\sect}[1]{\par\addvspace{9pt}{\large\sffamily\bfseries\color{ink}#1\par}\nobreak}
\newcommand{\subh}[1]{\par\addvspace{6pt}{\sffamily\bfseries\color{ink}#1\par}\nobreak}

\DeclareMathSizes{10.95}{10.95}{8}{8}
\DeclareMathSizes{12}{12}{9}{8}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{20}{20}{12}{9}
\begin{document}
\thispagestyle{first}
\pdfbookmark[1]{Side counts for simple Venn diagrams of convex polygons}{title}
{\sffamily\bfseries\fontsize{20}{23}\selectfont\color{ink}Side counts for simple Venn diagrams\\of convex polygons\par}
\vspace{3pt}
{\sffamily\textbf{Joshua Wicoff}\quad Independent Researcher\quad
\href{https://orcid.org/0009-0004-8884-2305}{\small ORCID 0009-0004-8884-2305}\par}
{\color{ink}\rule{\linewidth}{0.65pt}}\par
\textbf{Abstract.} For a simple $n$-Venn diagram of convex polygons whose shapes may differ, the minimum possible maximum is of order $2^{n}/n^{3/2}$ and the minimum total is of order $2^{n}/\sqrt{n}$. We count the crossings that straight sides can sustain in a band of radial ranks. For the matching construction, a recursive path of permutations organizes crossings into blocks. Repeated shifts of the input order distribute the bends among the named polygons. A second use of the path, with a prescribed reversal, gives directly congruent copies with fewer than $87\cdot 2^{n}/\sqrt{n}$ sides each. The bounds for the optimal side count under direct congruence still differ by a factor of order $n$.

\sect{1. The two side-count problems}

A polygon is a closed convex polygonal body with nonempty interior. Count maximal straight sides. For labels $0$ through $n-1$ and bodies $K_{i}$ define the strict region of $A$ by

\[
U_A=\bigcap_{i\in A}\operatorname{int}K_i\ \cap
     \bigcap_{i\notin A}(\mathbb R^2\setminus K_i).
\]

Each of these open sets must be nonempty and connected, including the exterior. We require all boundary contacts to be transverse crossings of two edge interiors, with no triple contact. These are our hypotheses throughout. Write $M(n)$ and $S(n)$ for the minima of the largest and the total side count, respectively, with shapes unrestricted. Write $K(n)$ for the least side count per copy when the bodies are direct images of one polygon by rotations and translations. The common shape may depend on $n$.

\textbf{Theorem $1$ (different shapes allowed).} The two sharp orders are

\[
\boxed{M(n)=\Theta(2^n/n^{3/2}),\qquad S(n)=\Theta(2^n/\sqrt n).}
\]

One family attains both upper orders simultaneously, with rational vertices. Requiring equal numbers of sides leaves both orders unchanged.

\textbf{Theorem $2$ (directly congruent copies).} Put $F_{m} = 2^{m}/\sqrt{m}$ for $m \ge 1$. The linear move count is the number of maximal runs of swap ranks increasing by one at each step, keeping the two ends separate. For $n \ge 2$ the word specified in \S{}\S{}3--5 and $7$ has a linear move count $r_{n}$ satisfying

\[
K(n)\le 8n+r_n-1 < 87F_n,\qquad r_n=\Theta(F_n).
\]

The common polygon's vertices, the rotation matrices and the translations may all have rational entries. The lower bound of \S{}2 gives $K(n) = \Omega (F_{n}/n)$. The two-sided estimate for $r_{n}$ concerns the moves in this word. The asymptotic order of $K(n)$ remains open here. For $n = 1$ a triangle gives all three minima.

\textbf{Background.} \href{https://hexagonmath.org/2612.08761v1}{Wicoff's earlier preprint, v1} already establishes all-$n$ existence with rational data, using at most $2^{n-1} + 8n - 1$ sides per copy. We retain the two opposite chains and the separation of the unused portions of each copy. The change is in the organization and drawing of the crossings. The construction for Theorem $1$ uses a single upper chain on each of $n$ separately closed polygons.

\href{https://doi.org/10.1007/s00454-007-1311-1}{Carroll, Ruskey and Weston, Theorem 2.3} give the lower bound $\lceil (2^{n}-2-n)/(n(n-2))\rceil$ for simple diagrams of convex $k$-gons, $n \ge 3$. Their scale is $2^{n}/n^{2}$. The window argument below gains a factor of order $\sqrt{n}$ for the largest side count and applies directly to the sum. Neither proof here assumes a symmetry of the arrangement.

\sect{2. How many crossings can a band of ranks contain?}

Choose $O$ in the common interior off all lines through two distinct events, where the events are corners and crossings. The bearing of each event is then distinct. On a ray from $O$ each body ends at one positive radius $R_{i}$, continuous in direction by convexity (equivalently, use its finitely many side inequalities). Rank these distances from farthest to nearest. A transverse crossing interchanges consecutive ranks. Indeed the ray is transverse to both sides, since their lines miss $O$, and the two lines have distinct directions. A corner changes the active side of one body.

Let $x_{j}$ count swaps of positions $j$ and $j+1$, and set $x_{0} = x_{n} = 0$. For $1 \le j < n$ the directions of a $j$-set $A$ are exactly those for which the least radius in $A$ exceeds the greatest outside $A$. Any intermediate radius works. This set of directions is open and is the continuous radial image of the connected strict region of $A$, which avoids $O$. It is nonempty and proper since some other $j$-set also occurs. Thus it is one open arc. The arcs for a fixed $j$ partition the circle minus precisely the rank-$j$ ties. Each such tie changes the set, and removing a positive finite number of points from a circle gives that many components. Consequently

\[
x_j=\binom nj\quad(1\le j<n),\qquad \sum_jx_j=2^n-2.
\]

Fix $1 \le a < b \le n$. Keep positions $a$ through $b$ inclusive. A side becomes active on entering this window or on replacing another side at a corner inside it. Reentry starts a fresh interval. Internal swaps leave both sides active. If $B$ is the total number of sides, the number of activations per turn is bounded by $B$ plus the two boundary swap counts at ranks $a-1$ and $b$.

\textbf{The circular seam.} At each internal swap charge the later of the two current starts, looking back from the swap. Each straight side subtends less than $\pi$ at $O$, so both starts exist unambiguously on that backward lift. Now fix one activation and lift it forward from its own start $\tau$. Every older partner in a swap charged to it was present immediately after $\tau$. Fix that list of $b-a$ other sides once. Each can cross the charged segment at most once, as two straight segments have at most one proper crossing. A cut through the interval leaves the same list and creates no activation. Counting charges gives

\[
B\ \ge\ \frac{\sum_{j=a}^{b-1}x_j}{b-a}-x_{a-1}-x_b. \tag{1}
\]

For $n \ge 100$ let $h = \lceil \sqrt{n}\rceil$. The central integers within $2h$ of $n/2$ carry at least $15/16$ of the binomial mass by Chebyshev's inequality and variance $n/4$. Immediately outside that interval take $h$ consecutive ranks on either side. They lie strictly between $0$ and $n$, since $3h < n/2$. Select $a-1$ on the left and $b$ on the right at minima in the two groups. Their counts sum to at most $2^{n}/(16h)$ by averaging. The internal ranks contain the central integers and $b-a \le 6h$. Hence

\[
B\ge\left(\frac{15}{96}-\frac1{16}\right)\frac{2^n}{h}
  =\frac{3\,2^n}{32\lceil\sqrt n\rceil}.
\]

The largest polygon has at least $B/n$ sides. This proves both lower estimates, including the one for direct congruence.

\sect{3. Complete paths on fixed labels}

Read a list from top to bottom. Swapping positions $j$ and $j+1$ changes only its $j$-element prefix set. A \textbf{drop} moves one label down through a nonempty consecutive block, using ranks $j$, $j+1$, $\ldots$, $j+d-1$. Conversely each such string is one drop. A rise through $d$ labels can be drawn as $d$ one-position drops of the displaced labels. A template specifies positions and moves. It acts on the actual names in its input. A slide of length zero is stationary and contributes zero swaps and zero drops, as in $R(1,0)$ when both chains are empty.

Impose the orders within disjoint lists called chains, leaving all other labels free. An ideal contains the predecessors of all its members. A path of linear extensions joined by adjacent swaps is \textbf{complete} if each ideal occurs as a prefix set in one nonempty consecutive run of states. For an open path the ends are separate times. Empty and full prefixes persist throughout. With $J$ ideals on $m$ labels, a complete open path has $J-m-1$ swaps. The first list supplies $m+1$ sets and every swap starts one new run.

\textbf{Two chains.} On chains $C$ and $D$ of lengths $c$ and $d$, the grid $G$ takes $CD$ to $DC$. Drop the last member of $C$ past $D$, then its predecessor, and continue to the first. At rank $j$ the number chosen from $C$ decreases in unit steps from $\min(c,j)$ to $\max(0,j-d)$. This number determines the ideal uniquely and takes every possible value. Thus the grid is complete. It uses $cd$ swaps and $c$ drops for positive lengths. If either length is zero it is stationary.

\textbf{Inverse convention.} A bar inverts the endpoint action. Reverse the order of the pieces, invert an isolated slide by a literal rise or fall and traverse each terminal grid in the opposite direction by dropping $D$ past $C$. For a positive grid this costs $d$ drops. For a $2$ by $2$ grid the forward ranks are $2312$. Literal reversal gives $2132$, whereas the opposite grid gives $2312$ on the exchanged lists.

To justify the substitution, first reverse the path literally. In a grid interval the surrounding prefix and suffix are fixed. Each varying global prefix is the fixed prefix joined to a local ideal. The opposite grid has exactly the same local sets in single runs and the same labeled endpoints as the literal inverse. A run touching a neighboring piece still meets it at the same endpoint. A run present at both ends fills the interval in either traversal. Thus the substitution preserves completeness, the labels at every join and the number of swaps. We prescribe no correspondence between the interior times of the two traversals.

\textbf{Free extension.} Let $U$ and $V$ be complete on the same order constraints, with the last list of $U$ equal to the first of $V$. In $T_{x}(U,V)$ fix the new free label $x$ first during $U$, drop $x$ to last, then keep it there during $V$. The action is $xL \to L'x$ if $U$ begins at $L$ and $V$ ends at $L'$. At proper rank $j$ the two classes are $x$ with an old $(j-1)$-ideal and an old $j$-ideal without $x$. The slide switches classes once at that rank. Its other swaps merely prolong runs. This proves completeness. Starting $x$ last and raising it between the pieces works by the same partition. We suppress the subscript when the input determines $x$.

\subh{The endpoint lemma}

For odd $k$ let $\pi _{k}(f)$ reverse the sequence of consecutive pairs following the first entry of a list $f$ of length $k$, keep each pair in order, and append that first entry. Thus $\pi _{1}$ is the identity and $\pi _{5}(12345) = 45231$.

\textbf{Lemma $3$.} For positive odd $k$ let $f$ consist of $k$ free labels and let $C$ and $D$ be chains of lengths $\ell \ge 0$ and $d \ge 0$. For $Z = CD$ there is a complete path $R(k,\ell )$ with action $f Z \to Z \pi _{k}(f)$. The parameter $D$ is suppressed. The action on $f$ is independent of the lengths. In particular an inverse beginning at $Zg$ must use $f = \pi _{k}^{-1}(g)$.

\textbf{Proof.} Use $T(G,\bar G )$ for $k = 1$. For $k = 3$ put $U = R(1,\ell )$ and take $T(T(U,\bar U ),T(\bar U ,U))$. Starting at $a b c Z$ the first inner extension gives $a c Z b$. Dropping $a$ gives $c Z b a$. In the second extension the inverse on $Z b$ restores $b Z$, so we exit at $Z b c a$. This includes empty chains.

Assume the lemma for $k$ and $k+2$ at all lengths. Make a path $A$ from $f x C D$ where $x$ is free. First apply $R(k,\ell +1)$ treating $xC$ as a chain. For $\ell = 0$ this is already complete, since the chain $x$ imposes no restriction. Its exit is $x D \pi _{k}(f)$.

For $\ell > 0$ write $C = yC'$. The first part ends at $x y C' D \pi _{k}(f)$. Drop $x$ to last, then between the fixed $y$ and $x$ use the inverse of $R(k,\ell -1)$ on $C' D \pi _{k}(f)$. The exit is $y f C' D x$. The same $\pi _{k}$ occurs at both lengths. At $\ell = 1$ this inverse still runs with first chain empty.

The first part covers precisely the ideals satisfying $y$ present implies $x$ present. The remaining ones have $y$ present and $x$ absent. Deleting $y$ identifies these with all ideals in the middle block. Because $y$ immediately follows $x$ before the slide, the rank-$j$ switch removes $x$ and leaves $y$ in the prefix, also at $j = 1$. Hence these two classes give a complete path.

Now define

\[
\begin{aligned}
B&=T(A,\bar A), &H&=T(B,\bar B),\\
I&=T(\bar B,R(k+2,\ell)), &R(k+4,\ell)&=T(H,I).
\end{aligned}
\]

For any free list $U$ of length $k+1$, $B$ takes $p U Z$ to $U Z p$, because the inverse receives exactly the exit of $A$ on the old names. Similarly $H$ takes $b c U Z$ to $c U Z b$. The joins of the final path, including the inverse of $B$ inside $I$, are

\[
\begin{aligned}
a\,b\,c\,U\,Z&\longrightarrow a\,c\,U\,Z\,b
 \longrightarrow c\,U\,Z\,b\,a\\
&\longrightarrow c\,b\,U\,Z\,a
 \longrightarrow b\,U\,Z\,c\,a\\
&\longrightarrow Z\,\pi_{k+2}(bU)\,c\,a
 =Z\,\pi_{k+4}(abcU).
\end{aligned}
\]

The last pair in the reversed sequence of pairs is $(b,c)$. Every extension has matching lists and is complete. This proves the lemma. $\square$

\sect{4. The common efficient path on free labels}

\subh{Lengths of terminal chains}

Stop the recursion at all occurrences of $G$, keeping multiplicity, inverted occurrences and empty grids. Let $c$ be the current first-chain length before inversion. Let $N(k,\ell )$ count these leaves and $W(k,\ell )$ sum $c+1$ over them. The second parameter chain has no influence. There are four copies of $A$ in $H$, two in $I$ and one remaining $R(k+2,\ell )$ in $I$. Thus for $V$ equal to $N$ or $W$,

\[
\begin{aligned}
 V(k+4,\ell)&=6V(k,\ell+1)+6V(k,\ell-1)+V(k+2,\ell),\\
 V(k,-1)&=0,\\
 N(j,\ell)&=2^j,\quad W(j,\ell)=2^j(\ell+1)\qquad(j=1,3).
\end{aligned}
\]

The missing branch at $\ell = 0$ accounts for the zero boundary. Substitution gives $W(k,\ell ) = 2^{k}(\ell +1)$. Write $N_{k} = N(k,0)$ and let $L_{k}$ be the sum of $c$ at initial length zero. Then $L_{k} = 2^{k}-N_{k}$.

\textbf{Lemma $4$.} For positive odd $k$,

\[
N_k\le\frac{4\cdot2^k}{\sqrt{3(k+1)}}.
\]

\textbf{Proof.} Dividing $N(k,\ell )$ by $2^{k}$ gives a survival probability. Start at height $\ell$ with budget $k$. At budget at least $5$ move up or down with probability $3/8$ each, spending four units, or hold with probability $1/4$, spending two. Kill at height $-1$ even on the last step. A survivor at budget $1$ or $3$ succeeds.

Start at zero and presample independent choices. Success requires survival of the first $t = \lceil (k-3)/4\rceil$ steps, since even spending four at each step cannot stop sooner. The number $J$ of nonzero steps among these choices is binomial with parameters $t$ and $3/4$. Conditional on $J = j$ the signs are fair. With $h \le \lfloor j/2\rfloor$ negative signs, reflect the steps through the first visit to $-1$ of each failing walk. One gets all walks with $h-1$ negative signs, because those walks end strictly positive and reflection through their first visit to $+1$ is inverse. For $h = 0$ the failing count is zero. More than $j/2$ negatives precludes survival. Subtracting and summing telescopes, giving

\[
\rho_j=2^{-j}\binom j{\lfloor j/2\rfloor},\qquad
\rho_{2h+1}=\rho_{2h+2}=\rho_{2h}\frac{2h+1}{2h+2}.
\]

Starting at $\rho _{0} = 1$, the inequality $(2h+1)(2h+3) \le (2h+2)^{2}$ gives $\rho _{j}^{2} \le 1/(j+1)$ by induction. Cauchy--Schwarz and integration of the generating function give

\[
\begin{aligned}
(N_k/2^k)^2&\le(\mathbb E\rho_J)^2\le\mathbb E(1+J)^{-1}\\
&=\int_0^1(1/4+3x/4)^t\,dx
=\frac{1-4^{-(t+1)}}{(3/4)(t+1)}
\le \frac{16}{3(k+1)}.
\end{aligned}
\]

Here $t+1 \ge (k+1)/4$, including $k = 1,3$. $\square$

\subh{Making the second chain free}

For even $m \ge 2$ take positive odd $a \le b$ with $a+b = m$ and $b-a \le 2$. Thus $a$ is $m/2$ for $m \equiv 2$ modulo four and $m/2-1$ otherwise. We need the outer path $R(a,0)$ with $D$ a list of $b$ \textbf{free} labels. Repeat the induction of Lemma $3$, now for this partial order. Replace the initial grid $CD \to DC$ of its one-label base by the inverse of the original $R(b,0)$, whose first chain is empty and whose second chain is $C$. The two actions are

\[
C\,D\longrightarrow\pi_b^{-1}(D)\,C,\qquad
D'\,C\longrightarrow C\,\pi_b(D').
\]

These are complete on one chain and $b$ free names. The two calls around the one-label drop cancel on names, restoring $D$ in its given order. The partition in $A$ imposes no restriction on $D$ and the remaining joins use only the endpoint action. This proves completeness with free $D$ and outer exit $D \pi _{a}(f)$. Even for $C$ empty the inner free path may have swaps. Only a terminal two-chain grid with an empty side is automatically stationary.

\textbf{Cost of $P_{m}$.} For even $m$ use this path as $P_{m}$. Each outer occurrence of length $c$ receives the same multiset of inner lengths $d$, since the parameter chain $C$ affects none of those lengths. Terminal grids, in either orientation, therefore account for exactly $L_{a}L_{b}$ swaps. Charge at most $c+d$ drops per grid and one drop per remaining swap. Let $p_{m}$ be the larger of the two directional costs with these piece boundaries retained. Completeness on $m$ free labels gives

\[
\begin{aligned}
Y_m&=2^m-m-1-L_aL_b\le 2^aN_b+2^bN_a,\\
p_m&\le Y_m+L_aN_b+N_aL_b\\
   &\le 2(2^aN_b+2^bN_a)\le16\sqrt{2/3}\,F_m .
\end{aligned}
\]

The last inequality uses Lemma $4$ and $a+1$, $b+1 \ge m/2$. Define $P_{1}$ stationary. For odd $m \ge 3$ put $P_{m} = T(P_{m-1},\bar P _{m-1})$. Its action is $xL \to Lx$. Since $2F_{m-1}/F_{m} \le \sqrt{3/2}$ for $m \ge 3$, the even estimate gives

\[
p_m\le 2p_{m-1}+m-1\le17F_m.
\]

Here $m \le F_{m}$, by checking $m = 1,2$ and using the increasing ratio $2^{m}/m^{3/2}$ from $m = 2$ onward. We may use $p_{m} \le 17F_{m}$ in both parities. $P_{2}$ is a single swap.

\sect{5. Closing a path and drawing its drops}

\textbf{The return seam.} Let $U$ be any complete path on $n-1$ free labels starting at $L$, $n \ge 2$. From $zL$ use $T(U,\bar U )$ with new label $z$, reaching $Lz$. Raise $z$ to first. At rank $j$ this raises the prefix from the first $j$ labels of $L$ to $z$ with the first $j-1$ labels of $L$. That is exactly the starting $j$-set. The open path has one run of each set, and the return extends the last run until the switch, then restores the first. Only the starting runs join across the circular seam. We have returned to the identical permutation with one cyclic run of every proper nonempty subset and

\[
X=(2^n-n-1)+(n-1)=2^n-2
\]

swaps. In particular rank $j$ changes exactly once for each $j$-set. This argument does not merge any drops across the start of the drawing.

\textbf{One bend per subsequent drop.} Choose a linear decomposition into drops starting at the prescribed initial permutation. Start at rational heights in strict order, with provisional slopes zero. For each drop choose a rational target in the intended gap of the passive rows at the current time, or below every row if going last. It is strictly below the moving row. Continue the passive lines for a sufficiently short positive rational time. Their strict order and the target gap persist. Take the moving row by a straight segment to the target at the new time. Its slope tends to minus infinity as duration tends to zero. Choose it below every current slope, including its previous one.

Against each passive line the height difference is affine. Exactly the passed rows change sign, once each, at distinct interior times in their prior order. No passive pair meets. The moving slope changes strictly downward while all passive segments continue. This produces concave piecewise affine graphs with rational knots. A decomposition into $r$ drops creates $r-1$ interior bends in total, because the first sets an initial slope. Every bend belongs to the descending label. A longer string may be split into drops if desired.

\textbf{From witnesses to connected regions.} In each of the two realizations below we will see every prefix at a strict witness and exactly the prescribed crossings. Each pair of rows has both relative orders, since each label alone occurs as a prefix. Every pair of boundaries thus intersects and their union is connected. Suppress the degree-two corners in the plane graph. It has $X$ vertices of degree four, $2X$ edges and by Euler's formula $X+2 = 2^{n}$ faces including the unbounded face. Strict membership is constant on a face. The $2^{n}$ witnessed sets force one face per set. This proves connectedness, including for the exterior.

\sect{6. Distributing the bends when shapes may differ}

\subh{Guard exits and load on each label}

Let $s = n-1$, $k = \lceil \log_{2} s\rceil$, $m = s-k$ and $q = 2^{k}$. Then $m \ge 1$ since $2^{s-1} \ge s$. On $m$ core labels define $W_{1}$ stationary and for $m \ge 2$ let $W_{m} = T(P_{m-1},\bar P _{m-1})$. Every forward call rotates its actual input list one place left, and each inverse call rotates one place right. Both cost at most

\[
D_1=0,\qquad D_m=34F_{m-1}+m-1\quad(m\ge2).
\]

Use the remaining labels as guards $g_{1},\ldots ,g_{k}$. An admissible input with $h$ guards is formed by adjoining $g_{1}$ through $g_{h}$ successively, each at either end. With zero guards perform $W_{m}$. Otherwise hold $g_{h}$ at its current end, run the forward call on the inner list, slide $g_{h}$ to the opposite end and run a second \textbf{forward} call on the inner list in its new order, holding $g_{h}$ there.

We prove simultaneously that the path is complete, the core shifts left by $2^{h}$ positions, and for $h \ge 1$ only the outermost guard changes its chosen end at exit. At $h = 0$ the core assertion is the action of $W_{m}$. At $h = 1$ the two core calls leave just the one guard to switch. For larger $h$ the first inner call toggles precisely $g_{h-1}$, leaving an admissible input. The second toggles that same guard back. The outer slide preserves inner order, so the two shifts add. The two inner paths may use different placements of the inner guards. Their actual lists match at the slide and each covers all inner ideals, as required by the falling or rising free extension in \S{}3. This proves the induction.

Let $B_{s}$ be the call with all guards initially at the front, $g_{k}$ first. It traverses $q$ identical forward core templates. If $V_{i}$ counts the prescribed drops charged to the name \textbf{starting} at core position $i$ in one template, the sum of $V_{i}$ is at most $D_{m}$. No guard slide permutes the core. Thus each core label visits any one starting position at most $\lceil q/m\rceil$ times. In the inverse path the $q$ inverse templates all shift right. They use their own load vector, whose sum is also at most $D_{m}$. Equality of the two vectors is unnecessary.

There are $q-1$ guard slides. A fall charges the guard once, and a rise charges each displaced label once. Thus a given name pays at most once per slide. Either direction charges each name at most

\[
A_s=\lceil q/m\rceil D_m+q-1=O(2^s/s^{3/2}).
\]

Indeed $s \le q < 2s$, $m/s$ tends to one, $\lceil q/m\rceil \le 2q/m$ and $q\cdot 2^{m} = 2^{s}$. For $s = 1$ the template is stationary and $A_{1} = 0$. Close $B_{s}$ by \S{}5. The two outer slides together charge $z$ once and each other name once. Each row thus has at most $2A_{s}+1$ drops.

\subh{A separate polygon for each row}

Rescale the common time interval affinely to $[-1/2,1/2]$. Let $U$ bound all absolute slopes and translate all graphs upward by the same rational constant so both endpoint heights of each exceed $2+2U$. Concavity keeps every graph positive. In the initial order choose strictly decreasing rational half-widths $w_{i}$ between one and two. Join the ends of row $i$ to $(-w_{i},0)$ and $(w_{i},0)$, add vertical sides down to height $-w_{i}$ and close by a horizontal bottom. The join slopes are respectively above $U$ and below $-U$. Thus each body is convex with rational vertices.

The wider polygon starts higher at each end of the central interval because the word is closed. It stays positive where the narrower join reaches zero. Affinity gives strict order over the shared extent of the two joins on each side. Its verticals are farther out and its bottom strictly lower. Thus all contacts are precisely the intended crossings. In the central strip the vertical gaps between graphs give the prefix witnesses. A positive height below every graph gives the full set, and a height above them gives the empty set. Apply the face argument of \S{}5.

Each graph contributes one edge plus its internal bend count, the joins two, the verticals two and the bottom one. Hence each polygon has at most $6+2A_{s}+1$ sides. The sum is at most $n$ times that bound. This matches \S{}2 in both orders. To equalize the counts, shave one isolated corner at a time on smaller polygons with a short rational cut between the incident edges. Choose each cut in a disk avoiding all other boundaries, nonincident edges and one fixed strict witness per set. It adds one side while preserving crossings and witnesses. The face count still applies. This proves Theorem $1$. $\square$

\sect{7. A prescribed reversal for congruent copies}

For the second realization we need a visit to the fully reversed list. Completeness gives no such guarantee. Define $E_{1} = P_{1}$ and $E_{2} = P_{2}$. For $m \ge 3$ start at $u v L$ with $L$ of length $m-2$.

$1$. Hold $u$ first and run $T(P_{m-2},\bar P _{m-2})$ on $v L$, giving $u L v$ with the original $L$.

$2$. Drop $u$ to last, giving $L v u$.

$3$. Keep $u$ last. Run $E_{m-2}$ on $L$ ahead of $v$, raise $v$ to first, then run $P_{m-2}$ on the actual list between $v$ and $u$.

Step $3$ is a rising extension by $v$. The whole path is a falling extension by $u$. Thus it is complete, and the smaller mark in step $3$ gives $\operatorname{reverse}(L) v u$. Write $q_{m}$ for the number of swaps up to the mark. The first two steps use $2^{m-1}-m$ and $m-1$ swaps. Therefore

\[
q_1=0,\quad q_2=1,\qquad q_m=2^{m-1}-1+q_{m-2}.
\]

The mark descends to a boundary of $E_{1}$ or $E_{2}$. Each replacement of a literally inverted terminal grid preserves its length and endpoints. At the base, $E_{2}$ is the single slide on two labels, and $E_{1}$ is stationary. Thus the mark survives inversion at the complementary index, even when a later grouping of swaps puts it inside a drop.

Let $e_{m}$ be the larger directional cost of $E_{m}$. The three extra motions cost at most $1+1+(m-2)$ forward and $(m-2)+(m-1)+1$ backward. There are three copies of $P_{m-2}$ in one direction or the other. Starting at $e_{1} = 0$, $e_{2} = 1$ gives

\[
e_m\le e_{m-2}+3p_{m-2}+2m-2\le55F_m.
\]

Indeed $F_{m-2}/F_{m} \le \sqrt{3}/4 < 1/2$ and $(55+3\cdot 17)/2+2 = 55$.

Close $E_{n-1}$ by \S{}5 from $z L$. During the inverse with $z$ last we visit $\operatorname{reverse}(L) z$ at swap $2^{n}-n-1-q_{n-1}$. Now let $r_{n}$ count \textbf{maximal} strings of consecutive ranks increasing by one, read linearly from the designated start. We may merge across internal joins. We count the last and first strings separately.

\[
\binom n{\lfloor n/2\rfloor}\le r_n\le 2e_{n-1}+n.
\]

Each move visits a given rank at most once. Conversely the central drop costs one and the return at most $n-1$. The central binomial coefficient is at least $(3/4)\cdot 2^{n}/(2\sqrt{n}+1)$, since at least $3/4$ of the mass lies within $\sqrt{n}$ of the mean by Chebyshev's inequality and the middle coefficient is largest. Thus $r_{n}$ has order $F_{n}$. Also $2F_{n-1}/F_{n} \le \sqrt{2}$, giving

\[
8n+r_n-1\le110F_{n-1}+9n-1
<(55\sqrt2+9)F_n<87F_n .
\]

For $n = 2,3,4$ the rank words are $11$, $212121$ and $32321231212321$. Their marks follow swaps $1,3,8$ and their linear counts are $2,4,8$. For $212121$ the strings are $2$, $12$, $12$, $1$. Joining the last to the first would charge three moves and lose a bend at the chosen start.

\sect{8. Two opposite chains on one polygon}

Draw the $r_{n}$ drops by \S{}5. In the open interval of strict reversed order following the marked exchange choose a rational time off all knots. This is possible even inside a drop. Cut all graphs there. Map the first part forward and the second backward onto $-1/2 \le w \le 1/2$. Call the resulting profiles $g_{i}^{+}$ and $g_{i}^{-}$. Both families are concave, since the parameter changes are affine, and both go from identity to reverse in decreasing height. Reading the upper family left to right and the lower right to left recovers the word. This second cut introduces endpoints only, leaving $r_{n}-1$ bends in total.

\subh{Assigning the profiles}

Label the rows $i = 0,\ldots ,n-1$ in initial order. As in Wicoff's earlier two-chain realization set

\[
\theta=\pi/n,\quad a=\tfrac14\sin\theta,\quad
Y=\tfrac14(3+\cos\theta),\qquad
t_i=\frac{a(2i-n+1)}{8n}.
\]

Start with a regular $2n$-gon of circumradius one, centered at the origin with a vertex upward. From every vertex cut off one quarter of each incident edge. The horizontal cuts have endpoints $(\pm a,\pm Y)$. Call the retained old edge portions connectors. Number the cuts from the top in the positive rotation direction modulo $2n$. The motion $M_{i}$ rotates by $i\theta$ then translates by $(t_{i},0)$. The top and bottom cuts of copy $i$ come from indices $-i$ and $n-i$. These pairs partition the $2n$ indices.

Take $G$ and $S$ bounding the absolute profile values and absolute w-slopes, respectively. Put $B = 1+G+2S$. In the coordinates of copy $i$ prescribe on each horizontal cut the central part

\[
\big(aw,\ \sigma[Y+\lambda(B+g_i^\sigma(w))]\big),
\quad -\tfrac12\le w\le\tfrac12,\quad \sigma\in\{+1,-1\}.
\]

Join its ends by straight segments to $(t_{i}\pm a,\sigma Y)$ on the matching sides. Pull each whole replacement back by $M_{i}^{-1}$. Retain all connectors. Each chain has now been assigned exactly once on the same polygon. Every copy carries all the chains. We verify their compatibility for one common $\lambda > 0$.

\subh{A simultaneous choice of clearance}

At $\lambda = 0$ we have the flat truncated polygon subdivided at the planned profile points. Keep just the profile ends and genuine internal bends as subdivisions. Its segments have positive lengths because $|t_{i}| < a/8$ and the joins have horizontal runs between $3a/8$ and $5a/8$. Let $\delta$ be the minimum distance between nonincident segments of this subdivided polygon. It is positive. In each flat copy remove the two designated horizontal chains, leaving a left and a right path including their endpoints. Let $\eta$ be the minimum vertical distance of all intermediate vertices of these paths, including subdivisions, from either strip line $y = \pm Y$. It is positive since the only boundary pieces on those lines are the designated cuts.

Before translation the flat polygon is invariant under every rotation used. Its side paths are graphs $x = f(y)$ on $[-Y,Y]$. Indeed convexity gives the left and right ends of each horizontal section, and no side edge is horizontal. Connector angles to the horizontal are odd multiples of $\theta /2$ modulo $\pi$, and the remaining cuts have angles nonzero multiples of $\theta$ modulo $\pi$. Thus both graphs are Lipschitz with constant $L = \cot(\theta /2)$.

The smallest translation gap is $\Delta = a/(4n)$. For two points on distinct translates of the same side we have $\Delta \le |\delta x|+L|\delta y|$, hence their distance is at least $\Delta \sin(\theta /2)$, including at unequal heights. Opposite paths have horizontal separation greater than $7a/4$ because the flat polygon contains $[-a,a] \times [-Y,Y]$ and the translation spread is below $a/4$.

Put $H = \lambda (B+G)$. The displacement of every vertex from its flat position is at most $H$ in every copy by isometry. The same holds on edges by interpolation. Choose $\lambda$ so that

\[
0<H<\min\left\{\frac{\delta}{2},\,
 \frac{3a}{8}\tan\frac{\theta}{2},\,
 \frac{\Delta}{2}\sin\frac{\theta}{2},\,
 \frac{7a}{8},\ \eta\right\}.
\]

\textbf{Turns and simplicity.} In outward height $\sigma y$ and increasing $x$, the join rise in absolute value is at least $\lambda (1+2S)$. The left join slope exceeds $\lambda S/a$, the right is below $-\lambda S/a$, and central slopes decrease at their actual bends between these bounds. Each join has absolute slope at most $8H/(3a) < \tan(\theta /2)$, so the turns onto and off the connectors remain strictly clockwise. Along the upper chain the determinant of successive vectors is the product of their horizontal runs times the change of slope, strictly negative. On the bottom, reflection of height and reversal of traversal cancel the two sign changes. These turns persist under pullback. Nonincident edges stay at distance at least $\delta -2H$, while adjacent ones meet only at their endpoint. The resulting simple polygon with all turns strictly clockwise is convex.

\textbf{Side paths and joins.} The two displacements together consume at most $2H$ of the inter-copy side clearances. Intermediate vertices remain strictly inside the strip by $\eta$, so by interpolation the open side paths do also. All strip endpoints are fixed and distinct between copies. Each designated chain except its old endpoints lies strictly outside the strip. This separates every unused chain from the two crossing families. At $n = 2$ the original polygon is a diamond, $a = 1/4$, $Y = 3/4$, $L = 1$ and $\Delta = 1/32$. The same strict choices work.

On either designated cut use outward height. For $i < j$ the left join of $i$ has already risen where $j$ begins and is higher at $x = -a/2$ by identity order. The right join of $j$ is higher at $x = a/2$ by reversed order and still has positive rise where $i$ ends. Affine differences preserve these inequalities over the overlaps. Opposite joins have disjoint horizontal ranges. All central domains coincide and the heights at each end are distinct. This leaves only the prescribed transverse crossings of edge interiors, with no triple point.

\subh{Witnesses, sides and rational data}

In each copy the four fixed endpoints span a rectangle containing $[-a/2,a/2] \times [-Y,Y]$. At each interior central abscissa the two designated boundary points therefore bound the vertical section, by convexity and the interior of this rectangle. A point between consecutive outward heights is strictly inside exactly the corresponding prefix. Every required order persists for positive time, including the orders bordering the cuts. The origin and a distant point witness the full and empty sets. Section $5$ now gives connected regions.

Every chain contributes two old endpoints and two central endpoints. The connectors add no further vertices. Across all $2n$ chains of this one polygon the only additional vertices are the $r_{n}-1$ bends. Hence the common polygon has at most $8n+r_{n}-1$ sides.

Strict supporting inequalities at nonincident vertices, disjointness of compact disjoint edge pairs, transverse interior crossings and separation of the finitely many crossing sites persist on an open neighborhood of the common polygon and the motions. Keep also a chosen witness for each set. An inside witness satisfies all supporting inequalities strictly, and an outside witness strictly violates at least one. Approximate the common vertices and translations by rationals. Since $0 \le i\theta < \pi$, approximate $\tan(i\theta /2)$ by rational $s$ and use as cosine and sine

\[
\left(\frac{1-s^2}{1+s^2},\frac{2s}{1+s^2}\right).
\]

These rotations have determinant $+1$. Apply them to the same rational polygon, keeping all data inside the neighborhood. The crossings, witnesses and face count survive even if horizontal alignment changes. This proves Theorem $2$. $\square$

\sect{9. Comparison and attribution}

For the exact comparison keep a summary for each direction of each piece. A nonempty word records its first rank, last rank and maximal linear move count. Offsetting adds to the two ranks. Concatenation adds the counts and subtracts one exactly when the next piece begins at rank $j+1$ after the preceding piece ends at rank $j$. Empty words are neutral. A positive grid and its opposite have summaries $(c,d,c)$ and $(d,c,d)$. No correction is made between the last and first ranks of the closed word.

The earlier \href{https://joshuawicoff.com/congruent-venn/Congruent-Venn-v1.pdf}{Wicoff construction, Theorem B} counts bends in a folded drawing. In that count the open bends satisfy $b_{1} = 0$ and $b_{m} = 2b_{m-1}+m-2$. The return adds $n-1$, giving $2^{n-1}-1$ bends. Thus one compares $8n-1+r_{n}$ with $8n-1+2^{n-1}$. The earlier comparator retains its own drawing convention.

\begin{center}\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrr@{}}
\toprule
$n$ & Present bound & Earlier bound \\
\midrule
2 & 17 & 17 \\
8 & 212 & 191 \\
52 & 2,260,006,323,020,178 & 2,251,799,813,685,663 \\
53 & 4,471,607,548,362,186 & 4,503,599,627,370,919 \\
64 & 8,676,975,085,614,177,276 & 9,223,372,036,854,776,319 \\
\bottomrule\end{tabular}\end{center}

With the smaller odd group first, the formulas agree for 2--4. The present bound is larger for 5--52 and smaller for 53--128. Thus the first strict improvement is at $53$. The asymptotic estimate proves eventual improvement. The finite calculation leaves the exact comparisons beyond $128$ unclassified. One can use the smaller bound at each size. None of these examples asserts small-$n$ optimality.

\textbf{Antecedents.} Wicoff's earlier paper identifies its reflected crossing order with \href{https://arxiv.org/abs/2601.06980}{Csan\'ady's cosine VennFan} related to Edwards' cogwheels. \href{https://webhome.cs.uvic.ca/~ruskey/Publications/VennSphere/VennSphereTwo.pdf}{Ruskey and Weston} trace antecedents to Anusiak and Gr\"unbaum. See also \href{https://webhome.cs.uvic.ca/~ruskey/Publications/VennSphere/Sym4VennG.pdf}{Mamakani and Ruskey} on reflected strips, \href{https://webhome.cs.uvic.ca/~ruskey/Publications/SixVenn/ConvexVenn_E.pdf}{Mamakani, Myrvold and Ruskey, \S{}3.4} on permutation sequences and prefix tests, and \href{https://doi.org/10.37236/1755}{Griggs, Killian and Savage} on symmetric chain decompositions.

\href{https://www.combinatorics.org/files/Surveys/ds5/VennGeometricEJC.html\#kgons}{The Ruskey--Weston survey} credits Gr\"unbaum with the pairwise side bound and an upper construction allowing different shapes. \href{https://arxiv.org/abs/cs/0512001}{Carroll, Ruskey and Weston, \emph{Which $n$-Venn diagrams can be drawn with convex $k$-gons?}} give the stronger earlier lower bound cited in \S{}1 and an example with seven congruent quadrilaterals. These historical comparisons follow the prior source record. No priority claim is made.

\textbf{Verification and contributions.} The \href{https://joshuawicoff.com/venn-side-counts/}{reproducibility supplement} checks finite instances, exact coordinates and the limits of the comparison. The all-$n$ proofs are independent of these computations. Joshua Wicoff directed the research. OpenAI GPT models developed the arguments, wrote and ran the checks and drafted the manuscript. No independent human verification is claimed. Original text is licensed under CC BY 4.0 and original code under MIT.
\end{document}